\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb{F}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\id}{\operatorname{id}}

\newcommand{\lean}[1]{\texttt{#1}}
\title{A Two-Message Distributed Interactive Proof\\ for $k$-Vertex-Connectivity}
\hypersetup{pdftitle={A Two-Message Distributed Interactive Proof for k-Vertex-Connectivity},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a distributed interactive proof with two messages for $k$-vertex-connectivity. The vertices of a connected $n$-vertex graph send random strings of $O(\log n)$ bits to an untrusted prover, the prover answers with one label for every vertex, and every vertex accepts or rejects after it has seen the labels of its neighbours. For $k\le n^{1-\delta}$ with a constant $\delta>0$, labels of $O(k\log n)$ bits give completeness and soundness error $n^{-\Omega(1)}$, and labels of $O(k^2\log n)$ bits do so for every $k$. The protocol is a version of convex embeddings over a finite field. The vertices choose the coefficients of a linear system at random, the prover solves it, and every vertex checks the rank of the vectors of its neighbours. Both theorems are proved in Lean without further hypotheses.
\end{abstract}

\section{Introduction}

In a \emph{distributed interactive proof}~\cite{kos} the vertices of a connected $n$-vertex graph $G$ verify a property of $G$ with the help of an untrusted prover. In a two-message public-coin protocol (dAM) every vertex $v$ sends a random string to the prover, and the prover, who knows $G$ and all random strings, returns a label to every vertex. Then every vertex sees its own random string and label and the labels and identifiers of its neighbours, and accepts or rejects. The \emph{completeness error} is the largest probability, over graphs with the property, that some vertex rejects an honest prover. The \emph{soundness error} is the largest probability, over graphs without the property, that some prover makes all vertices accept.

The vertices know $n$, $k$, $c$ and a bound $N=n^{O(1)}$, and have distinct identifiers from $[N]=\{0,\dots,N-1\}$. A graph is \emph{$k$-vertex-connected} if it has more than $k$ vertices and stays connected after the removal of any fewer than $k$ vertices. Random elements of finite sets are drawn exactly uniformly. Logarithms are to base $2$, and $n\ge2$.

\begin{theorem}\label{thm:one}
For every $k\ge2$ and $c\ge1$ there is a two-message public-coin protocol for $k$-vertex-connectivity with random strings of $O(c\log n)$ bits, labels of $O(k^2c\log n)$ bits, and completeness and soundness error at most $n^{-c}$.
\end{theorem}

\begin{theorem}\label{thm:two}
For all $k\ge2$, $1\le t\le n^2$ and $c\ge1$ there is a two-message public-coin protocol with random strings of $O(tc\log n)$ bits, labels of $O(tkc\log n)$ bits, completeness error at most $n^{-c}$ and soundness error at most $((k-1)/n)^t+n^{-c}$.
\end{theorem}

For $k\le n^{1-\delta}$ with a constant $\delta>0$, a constant $t$ gives error $2n^{-c}$ with labels of $O(k\log n)$ bits. No hypothesis on independent spanning trees is used. Table~\ref{tab} compares the bounds with those for proofs without interaction.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}l>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}
\toprule
$k$-vertex-connectivity, $k\ge5$ & Messages & Label size in bits\\
\midrule
Previous best bound, deterministic~\cite{cert} & prover only & $O(k^3\sqrt n\cdot\log^{2.5}n)$, if the Itai-Zehavi conjecture holds for $k$\\
\addlinespace
Deterministic~\cite{fans} & prover only & $O((k\log n+k^2)\log n)$\\
\addlinespace
Lower bound, deterministic~\cite{cert} & prover only & $\Omega((\log n)/k)$\\
\addlinespace
This paper, error $n^{-\Omega(1)}$ & vertices, then prover & $O(k\log n)$ for $k\le n^{1-\delta}$, $O(k^2\log n)$ for every $k$\\
\bottomrule
\end{tabular}
\caption{Label sizes for certifying $k$-vertex-connectivity.}\label{tab}
\end{table}

For $k\le4$ labels of $O(\log n)$ bits are possible without interaction~\cite{bfp,four}. The compiler of~\cite{npy} turns a verification that takes time $O(n)$ on a random access machine into a three-message protocol with $O(\log n)$ bits. On sparse subgraphs, and together with near-linear algorithms for bounded connectivity such as~\cite{fnsyy}, it suggests a polylogarithmic label size for constant $k$. The protocol here is direct, has two messages, and keeps the dependence on $k$ explicit.

\paragraph{Formal verification.} Theorems~\ref{thm:one} and~\ref{thm:two} are proved in Lean~4 with Mathlib, without further hypotheses (Section~\ref{sec:lean}).

\section{Vectors over a finite field}\label{sec:vectors}

Fix a prime $p>N$, and write $\id_v\in\F_p$ for the identifier of $v$. Let $r$ be a vertex. Call $v$ \emph{free} if $v\ne r$ and $v$ is not adjacent to $r$, and let $W$ be the set of free vertices. Let $\gamma_v\in\F_p$ be given for all $v$. Call $\gamma$ \emph{admissible} on a vertex set $K$ if $\gamma_v+\id_u\ne0$ for all $v\in K$ and $u\in N(v)$. Then put
\[c_{vu}=\frac1{\gamma_v+\id_u}\qquad\text{for $v\in K$ and $u\in N(v)$.}\]

Let $\gamma$ be admissible on $W$. A \emph{solution} at $r$ is a map $f\colon V-r\to\F_p^k$ with
\begin{equation}\label{eq:sol}
f(v)=\sum_{u\in N(v)}c_{vu}f(u)\qquad\text{for every free $v$.}
\end{equation}
The values on $N(r)$ are not restricted. Note that $r\notin N(v)$ for free $v$. Equation~\eqref{eq:sol} is a finite-field version of the convex embeddings of~\cite{llw}, with the field elements chosen by the vertices. For $K\subseteq W$ let $A_K$ be the matrix with rows and columns $K$, entries $1$ on the diagonal, $-c_{vu}$ for $uv\in E$, and $0$ elsewhere.

\begin{lemma}\label{lem:sound}
Let $S\subseteq V-r$ with $\abs S\le k-1$, let $K$ be a component of $G-S$ that does not contain $r$, and let $\gamma$ be admissible on $K$ with $\det A_K\ne0$. Then for every $f\colon V-r\to\F_p^k$ that satisfies \eqref{eq:sol} for all $v\in K$, and every $v\in K$, the vectors $f(u)$, $u\in N(v)$, span a space of dimension at most $k-1$.
\end{lemma}

\begin{proof}
No vertex of $K$ is adjacent to $r$, since $r\notin S\cup K$. So $K\subseteq W$, and $N(v)\subseteq K\cup S$ for $v\in K$. By \eqref{eq:sol} the restriction of $f$ to $K$ satisfies $A_Kf_K=Bf_S$ with a matrix $B$, so $f_K=A_K^{-1}Bf_S$. All vectors $f(u)$ with $u\in K\cup S$ lie in the span of $f(S)$, which has dimension at most $\abs S\le k-1$.
\end{proof}

\begin{lemma}\label{lem:det}
Let $d_K$ be the sum of the degrees of the vertices of $K$. For uniformly random $\gamma$, the probability that $\gamma_v+\id_u=0$ for some $v\in K$, $u\in N(v)$, or that $\det A_K=0$, is at most $2d_K/p$.
\end{lemma}

\begin{proof}
The first event has probability at most $d_K/p$. Multiply the row of $v$ by $\prod_{u\in N(v)}(\gamma_v+\id_u)$. The determinant of the resulting matrix is a polynomial $P$ in the $\gamma_v$ of total degree at most $d_K$. The coefficient of its monomial $\prod_v\gamma_v^{\deg v}$ is $1$, because only the diagonal entries reach degree $\deg v$ in $\gamma_v$. So $P\ne0$, and by the Schwartz-Zippel lemma $P$ vanishes with probability at most $d_K/p$. Where $\gamma$ is admissible, $\det A_K=0$ implies $P=0$.
\end{proof}

\begin{lemma}\label{lem:complete}
Let $G$ be $k$-vertex-connected with $m$ edges. Let $p>nk$. With probability at least $1-(2n+4)m/p$ over $\gamma$, there is a solution $f$ at $r$ such that for every free $v$ the vectors $f(u)$, $u\in N(v)$, span $\F_p^k$.
\end{lemma}

\begin{proof}
Let $v$ be free. By Menger's theorem there are $k$ paths from $r$ to $v$ that share only their ends. Without $r$ and $v$ they give $k$ disjoint paths $P_1,\dots,P_k$ in $G-r-v$, where $P_i$ leads from $s_i\in N(r)$ to $t_i\in N(v)$. Shorten each path so that $s_i$ is its only vertex in $N(r)$. Then all other vertices of the paths are free.

Consider the bordered matrix $D_v$ with rows $W\cup\{\tau_1,\dots,\tau_k\}$ and columns $W\cup\{s_1,\dots,s_k\}$. The row of $w\in W$ has entry $1$ in column $w$, $-c_{wu}$ in column $u$ for each neighbour $u$ of $w$ among the columns, and $0$ elsewhere. The row $\tau_i$ has a single entry $1$, in column $t_i$. This column exists, as $t_i$ is free or $t_i=s_i$.

\emph{The determinant of $D_v$ is not the zero function of $\gamma$.} It is linear in each row. Multiply the row of every $w\in W$ by $\prod_{u\in N(w)}(\gamma_w+\id_u)$. The determinant becomes a polynomial $P_v$ in $\gamma$ of total degree at most $2m$. For a free vertex $w$ on a path let $w'$ be its predecessor on the path, and substitute $\gamma_w=-\id_{w'}$. Since identifiers are distinct, the row of $w$ becomes a nonzero multiple of the unit vector of column $w'$. For a free vertex $w$ on no path take the coefficient of $\gamma_w^{\deg w}$. Its row becomes the unit vector of column $w$. The rows $\tau_i$ are the unit vectors of the columns $t_i$. So along $P_i$, with vertices $s_i,w_1,\dots,w_q=t_i$, the rows $w_1,\dots,w_q,\tau_i$ correspond to the columns $s_i,w_1,\dots,w_q$, and the whole matrix is a permutation matrix up to nonzero factors. Hence $P_v\ne0$.

\emph{Conclusion.} By the Schwartz-Zippel lemma and Lemma~\ref{lem:det} with $K=W$ (its proof does not use that $K$ is connected), with probability at least $1-(2mn+4m)/p$ the values $\gamma$ are admissible on $W$, $\det A_W\ne0$, and $\det D_v\ne0$ for all free $v$. Then \eqref{eq:sol} has a unique solution for any values on $N(r)$, and it is linear in them: $f(u)=\sum_{s\in N(r)}M_{us}f(s)$. By the Schur complement, $\det D_v=\pm\det A_W\cdot\det(M_{t_is_j})_{i,j}$, where $M_{us}=[u=s]$ for $u\in N(r)$. So for every free $v$ the matrix $(M_{us})$, $u\in N(v)$, $s\in N(r)$, has rank at least $k$. Choose the values $f(s)$, $s\in N(r)$, uniformly at random from $\F_p^k$. For fixed $v$, the determinant of the vectors $f(t_1),\dots,f(t_k)$ is a polynomial of degree $k$ in these values. It is not zero, since the rows $(M_{t_is})_s$ are linearly independent and can be completed by values $f(s)$ such that $f(t_1),\dots,f(t_k)$ is a basis. So it vanishes with probability at most $k/p$, and with positive probability it is nonzero for all free $v$, as $nk<p$.
\end{proof}

\section{The protocols}\label{sec:protocols}

If $k\ge n$, no graph with $n$ vertices is $k$-vertex-connected, and all vertices reject. Let $k<n$ from now on.

\paragraph{Certified root.} A label names the identifier of a root $r$ and contains a distance $\delta_v$. All vertices check that they have the same root as their neighbours, that $\delta_v=0$ if and only if $v$ has this identifier, and that a vertex with $\delta_v>0$ has a neighbour with distance $\delta_v-1$. If all accept, the root occurs in $G$. This takes $O(\log n)$ bits.

\paragraph{Check at a root.} The label of $v\ne r$ contains $f(v)\in\F_p^k$. Every free $v$ checks that $\gamma_v+\id_u\ne0$ for its neighbours $u$, that \eqref{eq:sol} holds, and that the vectors $f(u)$, $u\in N(v)$, have rank $k$. All these values are visible to $v$, and $v$ knows from the identifiers whether it is free.

\begin{proof}[Protocol and proof for Theorem~\ref{thm:one}]
Let $p$ be the smallest prime above $N$ and above $4kn^{c+3}$. By Bertrand's postulate $\log p=O(c\log n)$. Every $v$ sends one random $\gamma_v\in\F_p$. The prover names $k$ distinct roots $r_1,\dots,r_k$ with certificates, and for each root a solution $f_i$, all for the same $\gamma$. Every vertex checks that the $k$ roots are distinct, that its degree is at least $k$, and the check at each root.

\emph{Soundness.} Let $G$ not be $k$-vertex-connected. Fix a set $S$ with $\abs S\le k-1$ such that $G-S$ is disconnected. This choice depends only on $G$. By Lemma~\ref{lem:det} and a union bound over the components of $G-S$, with probability at least $1-4m/p\ge1-n^{-c}$ every component $K$ of $G-S$ satisfies $\det A_K\ne0$ and has $\gamma_v+\id_u\ne0$ for $v\in K$, $u\in N(v)$. The matrix $A_K$ does not depend on a root. Suppose this holds and that the root certificates are accepted. One of the $k$ roots, say $r$, is not in $S$. Let $K$ be a component of $G-S$ without $r$. By Lemma~\ref{lem:sound} every vertex of $K$ sees rank at most $k-1$ for the root $r$, and rejects, whatever the prover sent.

\emph{Completeness.} If $G$ is $k$-vertex-connected, $n\ge k+1$ and all degrees are at least $k$. By Lemma~\ref{lem:complete} and a union bound over the roots, suitable solutions exist with probability at least $1-k(2n+4)m/p\ge1-n^{-c}$, since $(2n+4)m\le(n+2)n^2\le2n^3$.

The labels have $O(k\log n)$ bits for the roots and $k\cdot k\cdot\ceil{\log p}$ bits for the solutions.
\end{proof}

\begin{proof}[Protocol and proof for Theorem~\ref{thm:two}]
Every $v$ also sends $t$ random numbers $\rho^1_v,\dots,\rho^t_v\in[q]$, with $q=2tn^{c+2}$, and now $p$ is the smallest prime above $N$ and above $4tn^{c+3}$. The prover names, for $i=1,\dots,t$, the vertex $r_i$ with the largest $\rho^i$ and this value $R_i$, with a certificate. Every vertex checks that it has the same $R_i$ as its neighbours, that $\rho^i_v\le R_i$, and that equality holds if and only if $v=r_i$. It also checks its degree and the check at each root. Since $t\le n^2$, $\log q$ and $\log p$ are $O(c\log n)$.

\emph{Soundness.} If all vertices accept, $r_i$ is the unique vertex with the largest $\rho^i$. Extend the definition of $r_i$ to ties by a uniformly random choice among the largest. Then $r_1,\dots,r_t$ are independent and uniform in $V$, and independent of $\gamma$. Let $S$ be as before. The probability that all $r_i$ lie in $S$ is at most $((k-1)/n)^t$. Otherwise some $r_i$ is not in $S$, and the argument for Theorem~\ref{thm:one} applies, with error at most $4m/p\le n^{-c}$.

\emph{Completeness.} For each $i$ a tie for the largest value has probability at most $n^2/(2q)$, in total at most $n^{-c}/4$. Condition on the $\rho$. By Lemma~\ref{lem:complete}, the solutions exist for all roots except with probability $t(2n+4)m/p\le n^{-c}/2$.
\end{proof}

\section{Lean and script}\label{sec:lean}

The Lean files (Lean~4 with Mathlib) use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. No theorem in them has an unproved premise. The paths that Lemma~\ref{lem:complete} takes from Menger's theorem come from Hall's theorem, which is in Mathlib.
\begin{itemize}
\item \lean{theorem1} and \lean{theorem2}: the theorems for a prime $p>N$ above the thresholds of Section~\ref{sec:protocols}, with the errors $n^{-c}$ and $((k-1)/n)^t+n^{-c}$. Soundness holds against all labels, also with unbounded distances, and the honest labels have distances below $n$. \lean{exists\_prime} gives a prime of the size used here.
\item \lean{span\_ne\_top\_of\_cut}, \lean{card\_cutMatrix\_singular\_le} and \lean{exists\_solution\_at\_root}: Lemmas~\ref{lem:sound}, \ref{lem:det} and~\ref{lem:complete}.
\item \lean{card\_label\_le} and \lean{card\_randomLabel\_le}: one label takes at most $k(k+2)L$ and $t(k+3)L$ bits, if $n$, $p$ and $q$ are at most $2^L$. The bounds in $O$-notation follow with $L=O(c\log n)$, since $p\le2\max(N,\text{threshold})$, $k<n$ and $t\le n^2$.
\item \lean{kConnected\_triangle}, \lean{triangle\_wins} and \lean{path\_not\_kConnected}: the hypotheses on the graph hold in small examples on both sides. On the triangle, where no vertex is free, the honest prover succeeds for $k=2$ and $p=53$.
\end{itemize}
Probabilities are numbers of outcomes divided by the number of all outcomes of the random strings.

A script works over $\F_p$ with $p=2^{61}-1$. With unit vectors as the values on $N(r)$ it checks on random graphs that, for every free $v$, the rank of $f(N(v))$ equals the largest number of disjoint paths from $N(r)$ to $N(v)$ in $G-r$. On graphs with a planted cut of $k-1$ vertices it checks that the rank is at most $k-1$ in the component without the root. The Lean files and the script are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/k-connectivity-interactive-proof}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the Lean files and the check scripts, and to draft the text.

\end{document}